\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=15.85cm,textheight=24.9cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Positive-measure nontrivial fibers of weakly quasiconformal maps},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Mathematics},pdfkeywords={Weak quasiconformality, conformal modulus, metric spheres, nontrivial fibers}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Positive-measure nontrivial fibers]{Positive-measure nontrivial fibers of weakly quasiconformal maps}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Mod}{\operatorname{Mod}}
\newcommand{\HH}{\mathcal H}
\newcommand{\Lip}{\operatorname{Lip}}
\begin{document}
\begin{abstract}
For every $n\ge3$ and $1\le k\le n-2$ we construct a weakly $1$-quasiconformal map between compact geodesic metric $n$-spheres of finite Hausdorff $n$-measure, whose non-singleton fibers are isometric to closed Euclidean unit $k$-balls. The set of their image points can occupy an arbitrarily large fraction of the target's Hausdorff $n$-measure while every family of nonconstant curves meeting it has zero conformal modulus.
\end{abstract}
\maketitle

\section{Introduction}
The classical uniformization theorem identifies simply connected Riemann surfaces with standard conformal models. In metric geometry an analogous question concerns the existence of parametrizations controlled by quasisymmetry or quasiconformality, without a prescribed smooth Riemannian structure. For example, Bonk and Kleiner \cite{BK} proved that an Ahlfors \(2\)-regular, linearly locally contractible metric \(2\)-sphere is quasisymmetrically equivalent to the round sphere. Rajala \cite{Rajala} developed a modulus-based characterization for metric surfaces of locally finite Hausdorff \(2\)-measure. These results exhibit the importance of curve families in nonsmooth uniformization.

The modulus formulation also makes sense for a continuous surjective limit of homeomorphisms, where fibers need not be singletons. The measure of the set on which a parametrization ceases to be injective is central to the use of such maps in measure and integration problems. In dimension two, the positivity of the modulus of curves joining disjoint nondegenerate continua supplies a constraint on possible collapsed sets, while in higher dimensions the same constraint is absent even in some spaces with strong geometric bounds \cite{Romney}. It is therefore natural to ask which conclusions about the exceptional set still follow from the modulus inequality and finite-dimensional Hausdorff measure.

Throughout we use Hausdorff measure normalized to agree with Lebesgue measure in Euclidean space. The conformal modulus of a curve family $\Gamma$ in a metric $n$-manifold is
\[
 \Mod_n(\Gamma)=\inf_\psi\int\psi^n\dd\HH^n,
\]
where the infimum is over nonnegative Borel functions $\psi$ whose line integral along every locally rectifiable curve in $\Gamma$ is at least one. Under the convention that tests admissibility on constant curves as well, any family containing a constant curve has infinite modulus. We call a closed set a zero-modulus set if the family of all nonconstant curves meeting that set has conformal modulus zero. A weakly $K$-quasiconformal map, in the convention of Romney \cite[Section 2]{Romney}, is a continuous surjection between metric $n$-manifolds that is a uniform limit of homeomorphisms and satisfies $\Mod_n(f\Gamma)\ge K\Mod_n(\Gamma)$ for every curve family $\Gamma$. In this convention our maps satisfy the inequality with $K=1$.

For a map of this type between metric surfaces, the set of target points with more than one preimage has zero area, as established in the measure-theoretic analysis of Ntalampekos--Romney \cite[Section 7]{NR}. Romney \cite[Theorem 1.1 of the arXiv version]{Romney} shows that an Ahlfors three-regular, linearly locally connected metric space may have a nondegenerate continuum of zero capacity, and his Proposition 4.1 describes the conformal modulus preservation of a corresponding collapse to a single image point. In \cite[Question 4.2 of the arXiv version]{Romney} he asks whether for weakly quasiconformal maps between arbitrary metric $n$-manifolds of locally finite Hausdorff $n$-measure the non-singleton fiber values must still have measure zero. In contrast to a collapse of just one continuum to a single point, the example below has a whole set of such values with positive \(n\)-dimensional measure, even as close to the total target measure as desired. Our construction establishes this phenomenon for compact geodesic topological spheres in every dimension \(n\ge3\). The geometry of the fibers is prescribed: each non-singleton fiber is a Euclidean \(k\)-ball for any \(1\le k\le n-2\). The map is conformal in its local metric factor away from the collapsed set, while the preimage and image of that set have zero conformal modulus for families of nonconstant curves meeting them. The example therefore separates the information provided by conformal modulus from the size of the non-injective target set in Hausdorff measure.

\begin{theorem}\label{main}
Fix integers $n\ge3$, $1\le k\le n-2$, and $\epsilon\in(0,1)$. There exist compact geodesic metric spaces $X,Y$, each homeomorphic to $S^n$ and of finite Hausdorff $n$-measure, and a weakly $1$-quasiconformal map $f:X\to Y$ such that, with
\[
 B=\{y\in Y:\# f^{-1}(y)>1\},\qquad A=f^{-1}(B),
\]
every non-singleton fiber is isometric in $X$ to the closed Euclidean unit $k$-ball and
\[
 \HH_Y^n(B)>(1-\epsilon)\HH_Y^n(Y)>0 .
\]
Both $A$ and $B$ are closed zero-modulus sets. On their complements the map is a homeomorphism with a continuous positive local factor of distance change, and every curve family with no constant images has equal conformal modulus on both sides.
\end{theorem}

\begin{corollary}\label{cor:nonadditive}
There exist two disjoint compact subsets of the source sphere with the same positive-volume image. Consequently $S\mapsto\HH_Y^n(f(S))$ is not even finitely additive on Borel subsets of the source in general.
\end{corollary}

The role of stronger geometric conditions, such as global Ahlfors regularity or linear local contractibility of both spheres, is a natural further question. The codimension restriction $n-k\ge2$ allows transverse connections in the graph and ensures integrability of the polar energy. Section~\ref{sec:transfer} establishes modulus transfer off closed polar sets (Lemma~\ref{transfer}); Section~\ref{sec:graph} constructs the graph metric, the weighted quotient and the doubled spheres; Section~\ref{sec:volume} computes the source and target measures using the graph Jacobian and the metric on $B$; Section~\ref{sec:complete} completes the proofs of Theorem~\ref{main} and Corollary~\ref{cor:nonadditive}.

\section{Modulus transfer off closed exceptional sets}\label{sec:transfer}
We record a direct form of the modulus argument that also clarifies the treatment of locally rectifiable curves.

\begin{lemma}\label{transfer}
Let $X,Y$ be compact metric spaces of finite Hausdorff $n$-measure, $n>1$, and let $f:X\to Y$ be a continuous surjection. Let $r:X\to[0,\infty)$ be Lipschitz, with zero set $A$, and put $B=f(A)$, where $f^{-1}(B)=A$ and $B$ is totally disconnected. Suppose $f$ is a homeomorphism on the complements and that the continuous positive function $w$ on $X\setminus A$ satisfies
\begin{equation}\label{ratio}
 \lim_{\substack{x',x''\to x,\ x'\ne x''\\ x',x''\notin A}}
 \frac{d_Y(fx',fx'')}{d_X(x',x'')}=w(x)
 \quad (x\notin A),\qquad
 \int_X r^{-n}\dd\HH_X^n<\infty ,
\end{equation}
where $r^{-1}=+\infty$ on $A$. Then $A$ and $B$ are zero-modulus sets and $\Mod_n(\Gamma)\le\Mod_n(f\Gamma)$ for every curve family, with equality if no image curve is constant.
\end{lemma}
\begin{proof}
\noindent\emph{Step 1: Volume change on the complements.} We first establish the measure identity off the exceptional sets. For any Borel $S\subset X\setminus A$,
\begin{equation}\label{volumechange}
 \HH_Y^n(f(S))=\int_S w(x)^n\dd\HH_X^n(x).
\end{equation}
Indeed, fix $0<\delta<1/2$. Each $x$ of the complement has a sufficiently small neighborhood on which both $w$ and every pairwise distance ratio under $f$ lie between $(1-\delta) w(x)$ and $(1+\delta) w(x)$, by continuity and the two-point limit. A countable such cover exists by separability, and by removing earlier neighborhoods it becomes a Borel partition. On each part the Lipschitz bounds give upper and lower Hausdorff measure comparisons between its source and target measures with factors $((1\pm\delta)w(x))^n$. The integral of $w^n$ on that part has the same two bounds. The images of different parts are Borel and disjoint by the complement homeomorphism, so summing gives both comparisons between the two sides of \eqref{volumechange} with factors $((1+\delta)/(1-\delta))^{\pm n}$. Letting $\delta\downarrow0$ gives \eqref{volumechange}.

\noindent\emph{Step 2: Line integrals and modulus on the complements.} On compact subarcs contained in $X\setminus A$, the map is locally bi-Lipschitz and the metric speed of the image of an absolutely continuous parameterized curve is $w$ times the original speed almost everywhere, by \eqref{ratio}. One can equivalently derive the length identity by subdividing a rectifiable subarc into pieces lying in the neighborhoods of uniform scale comparison used above, and letting $\delta\downarrow0$. Therefore for any locally rectifiable curve entirely in the complement, with possible infinite total length, line integrals transform using the factor $w$ (exhaust by compact subarcs). The inverse preserves local rectifiability there, with reciprocal factor. Combining this with \eqref{volumechange}, every curve family entirely in the complement has the same modulus as its image: pull back a target admissible density $\psi$ to $(\psi\circ f)w$ on the complement, extended by zero to $A$, and conversely push forward a source density divided by $w$, extended by zero to $B$. Both line integrals and $n$-power energies match.

\noindent\emph{Step 3: Zero modulus of curves meeting $A$ or $B$.} The function $r^{-1}\in L^n(X,\HH_X^n)$ has infinite line integral on every nonconstant locally rectifiable curve meeting $A$. For a curve entirely in $A$ the integral is infinite because its nonconstant rectifiable subarc has positive length. Otherwise take an interval in the parameter set where the curve is in $X\setminus A$ and an endpoint of this interval where it tends to $A$. For compact subarcs in the interval, parameterize by arclength and use Lipschitzness of $r$ to get
\[
 |\log r(x_1)-\log r(x_2)|\le \Lip(r)\int r^{-1}\dd s_X.
\]
As one endpoint tends to the zero set, the left side is unbounded. This also covers a curve which meets $A$ at an endpoint. Scaling this density by an arbitrarily small positive constant thus proves that $A$ is a zero-modulus set.

Define a Borel target density by
$\sigma(fx)=(r(x)w(x))^{-1}$ on $X\setminus A$ and $\sigma=0$ on $B$. By \eqref{volumechange} its $n$-power target integral equals the integral of $r^{-n}$ on the source complement and is finite. Since $B$ is totally disconnected, the image of a nonconstant continuous curve meeting $B$ cannot be contained in $B$. Thus it has a parameter interval in the complement tending at an endpoint to $B$. On this interval its inverse image lies in the source complement and $r$ tends to zero at that endpoint: otherwise along a sequence the inverse points would stay in a compact subset of the complement, with some limit mapping to $B$, contrary to $f^{-1}(B)=A$. Apply local line-integral change of variables on compact subarcs of the interval. The integral of $\sigma$ there equals the source integral of $r^{-1}$, which tends to infinity by the logarithmic estimate. This applies to every nonconstant locally rectifiable target curve meeting $B$, so scaling $\sigma$ proves the zero-modulus assertion for $B$.

\noindent\emph{Step 4: Reduction to the complements.} Modulus is monotone and countably subadditive on families; this follows directly by taking the $n$-th root of the sum of the $n$-th powers of admissible densities, whose energy is the sum of the individual energies and which dominates each density. In particular zero-modulus subfamilies can be deleted without changing modulus. From a curve family with no constant image curves, delete all the nonconstant curves meeting $A$; these and their nonconstant images have zero modulus. The remaining correspondence lies in the complements and has equal modulus as shown already. If constant image curves are in the original family, the target modulus is infinite under the constant-curve convention, giving the requested inequality automatically. Under the convention that excludes constant curves from admissibility, one can discard them as well: a collapsed nonconstant source curve lies entirely in its fiber over $B$ and hence in $A$, and has zero modulus with all such curves. Thus $\Mod_n(\Gamma)\le\Mod_n(f\Gamma)$ holds with either convention, with equality when no image curve is constant.
\end{proof}

\section{The graph metric and a family of collapsed balls}\label{sec:graph}
\subsection{Parameters and the source graph}
Fix $n,k$ as in the theorem and write
\[
 m=n-k\ge2,\qquad b=2^{2n},\quad
 \beta=\frac{\log2}{\log b}=\frac1{2n},\quad
 \alpha=1-\frac1n,\quad \gamma=\beta(1-\alpha)=\frac\beta n .
\]
Let $C\subset[0,1]$ be the Cantor set obtained by retaining the two extreme subintervals of relative length $1/b$ at every step, and set $E=C\times\{0\}^{m-1}$ in $\mathbb R^m$. Use $Q=[-2,2]^m$, $P=Q\times\overline B^k(0,2)$, and the nonnegative functions
\[
 \rho(z)=\dist(z,E),\qquad H(z)=T\rho(z)^\beta,
 \qquad r(z,v)=H(z)+(|v|-1)_+,
\]
where $T\ge1$ is a parameter to be chosen. Let $X_0$ be the graph of $(z,v)\mapsto H(z)$ over $P$, with the intrinsic Euclidean length metric, and use the coordinates $(z,v)$ to identify its points with elements of $P$. The zero set of $r$ is $A_0=E\times\overline B^k(0,1)$. Orthogonal projections to the graph's horizontal, fiber and height coordinates do not increase graph lengths. Thus $d_{X_0}$ dominates the Euclidean base-coordinate distance and $r$ is $2$-Lipschitz, since it is the sum of two functions each $1$-Lipschitz in the graph length metric.

Define a second path cost on this graph by
\[
 w(x)=r(x)^{-\alpha}\quad(x\notin A_0),\qquad
 w(x)=0\quad(x\in A_0),
\]
integrated against $X_0$-arclength along rectifiable curves. Let $\widetilde d(x,y)$ be the infimum of such costs over connecting graph curves. We prove this pseudodistance is finite and has exactly the stated zero fibers. Quotient by its zero relation to obtain $Y_0$, with projection $f_0:X_0\to Y_0$ and distance induced by $\widetilde d$.

\subsection{Local paths and topology}
Away from $\rho=0$, the graph is locally a Lipschitz graph, since $\rho$ is $1$-Lipschitz and the derivative of $T t^\beta$ is bounded on compact intervals bounded away from zero. In such regions both ordinary local graph distances and, on the complement of $A_0$, weighted costs are locally bounded above by constants times Euclidean distance. To handle points on the entire fiber-coordinate region with $z\in E$, fix $e\in E$ and write $z=(z_1,z_\perp)\in\mathbb R\times\mathbb R^{m-1}$, $0<h=|z-e|\le1$. With $v$ fixed, move $z_\perp$ outward along its ray to length $h$, then move the first coordinate $z_1$ to the first coordinate of $e$ while holding the transverse vector of length $h$, and finally bring this transverse vector to zero. If $z_\perp=0$, use any transverse unit direction, possible since $m\ge2$. As the first coordinate remains in $[-1,2]$ and transverse length is at most one, the entire path stays within $Q$. On radial transverse portions with transverse length $t>0$, $\rho\ge t$ and the Euclidean graph speed per unit $t$ is at most $1+T\beta t^{\beta-1}$, using the chain rule almost everywhere for the Lipschitz distance function away from zero. The middle portion has length at most $h$ in the base and the same derivative upper bound with $h$ replacing $t$. These estimates are integrable to $t=0$ and justify rectifiability including the endpoints by continuity.

For the weighted cost, the factor along such portions is at most $T^{-\alpha}\rho^{-\alpha\beta}\le T^{-\alpha}t^{-\alpha\beta}$. Integrating the speed bounds on the radial segments up to $h$ gives a sum bounded by a constant times
\[
 T^{-\alpha}h^{1-\alpha\beta}
  + T^{1-\alpha}h^{\beta(1-\alpha)};
\]
both powers are positive. For $0<h\le1$, the first exponent is larger than or equal to $\gamma$, and since $T\ge1$ this is at most $CT^{1-\alpha}h^\gamma$. The middle segment obeys the same bound. Thus
\begin{equation}\label{localpath}
 d_{X_0}((z,v),(e,v))\le CT h^\beta,\qquad
 \widetilde d((z,v),(e,v))\le CT^{1-\alpha}h^\gamma .
\end{equation}
For $h=0$ both distances vanish. The constants depend only on $n,k$.

On the fixed fiber $z=e$, movement costs exactly Euclidean length in $X_0$, since the graph height is constant and horizontal projections give the opposite lower bound. Along the fiber outside the unit ball the radial cost of reaching that ball is $\int_0^{|v|-1} t^{-\alpha}\dd t=(|v|-1)^{1-\alpha}/(1-\alpha)$, finite since $\alpha<1$; movement inside that ball has zero target cost. At fiber points of radius greater than one, sufficiently short straight connecting segments remain outside the unit ball and their positive weights are uniformly bounded above. These facts yield local finite cost and local continuity in $v$ everywhere, including unit-ball boundary points by the radial bound and movement inside. 

Combining with \eqref{localpath} (first moving the base to the fixed $e$ at the varying $v$), both graph distances and weighted costs tend to zero when the base coordinates tend to a point with $z=e$. At other base points local Lipschitz estimates give the same conclusion by short straight base curves inside the convex domain $P$. Since $P$ is path connected, finitely many such local connections along a parameter path give finite graph distances and finite weighted costs between arbitrary points. The graph length metric dominates the base distances and is continuous in the parameter topology, so $X_0$ has precisely the topology of $P$ and is compact. The projection to $Y_0$ is continuous by the same local estimates.

At any $x\notin A_0$, the weight is continuous and positive in a sufficiently small $X_0$-ball about $x$. Leaving that ball from $x$ costs a positive amount because until its first exit the path has length at least the ball radius and has weight bounded below. Thus $x$ is not identified with any distinct point: for another point, use a small enough ball excluding it. Moreover for two points tending to $x$ the ratio of the weighted distance to the graph distance tends to $w(x)$. Indeed fix a small ball with weight between $(1-\delta)w(x)$ and $(1+\delta)w(x)$; paths between sufficiently close points which stay in the ball have costs bounded below by $(1-\delta)w(x)$ times graph distance. Any escaping path has a fixed positive lower cost. Near-minimizing source paths between the two points eventually stay within the ball because their ordinary lengths tend to zero, giving the upper bound $(1+\delta)w(x)$ times graph distance and letting the lower bound apply to near-minimizing weighted paths. Let $\delta\downarrow0$ to obtain \eqref{ratio} on the complement.

\subsection{Distinct fibers have positive distance}
For any rectifiable graph path $\zeta$ parameterized by $X_0$-arclength, the Lipschitz function $r$ composed with the path is absolutely continuous with derivative bounded by two. Its derivative vanishes almost everywhere on $\{s:r(\zeta(s))=0\}$ (at density points of that level set, differentiability gives the zero derivative). For any $\eta>0$ the derivative of $(r+\eta)^{1-\alpha}$ consequently has magnitude at most $2(1-\alpha)r^{-\alpha}$ where $r>0$, and zero almost everywhere on the zero set of $r$. Integrating and letting $\eta\downarrow0$ proves for every subarc between points $x_1,x_2$,
\begin{equation}\label{height}
 |r(x_1)^{1-\alpha}-r(x_2)^{1-\alpha}|
   \le 2(1-\alpha)\int w\dd s_{X_0}.
\end{equation}
In particular any rectifiable path joining a point of $A_0$ to a point $x\in X_0$ has weighted cost at least $r(x)^{1-\alpha}/(2(1-\alpha))$.

Write $b_e=f_0(e,0)$ for the image of the fiber unit ball; all of that ball is identified, as seen above. For distinct $e,e'\in E$, put $h=|e-e'|$. At the first level of the Cantor construction at which they lie in different child intervals of their common parent of length $l$, one has $(1-2/b)l\le h\le l$. The midpoint of the central gap inside this parent lies at distance at least $(1-2/b)l/2$ from $C$. For any connecting graph curve from the fiber at $e$ to that at $e'$, the first base coordinate, being continuous, passes through the gap midpoint. At that point $\rho\ge c h$ and consequently $r\ge c^\beta T h^\beta$. Applying \eqref{height} from the zero-cost starting fiber to this point gives a lower bound of $c'T^{1-\alpha}h^\gamma$ on its weighted cost. 

The paths in \eqref{localpath} with fixed $v=0$ give the opposite upper bound. We conclude
\begin{equation}\label{snow}
 cT^{1/n}|e-e'|^{\beta/n}
 \le d_{Y_0}(b_e,b_{e'})
 \le CT^{1/n}|e-e'|^{\beta/n}.
\end{equation}
Together with the non-collapsing property off $A_0$, this identifies all zero relation classes exactly: for each $e\in E$ the ball $\{e\}\times\overline B^k(0,1)$ is one class, while all other points are singleton classes. In particular $B_0=f_0(A_0)$ is homeomorphic to the Cantor set by \eqref{snow}, hence is totally disconnected. Compactness of $X_0$ and continuity of the quotient projection imply compactness of the metric space $Y_0$. The complement map is a homeomorphism: if its target points converge to a point outside $B_0$, any convergent subsequence of their inverse points in compact $X_0$ must limit to the unique preimage, and this proves inverse continuity.

Both spaces are length spaces and hence geodesic by compactness. For $X_0$ this follows directly from the intrinsic graph length definition: distances along a rectifiable graph path are bounded above by lengths of its subarcs, and since ambient chord distance is bounded by the intrinsic distance, the path's intrinsic metric length equals its ambient graph length. For $Y_0$, the image of a graph path has metric length at most its weighted cost, by applying the cost-definition upper distance bound on each subarc and summing over partitions. Therefore the length infimum in $Y_0$ is at most the infimum of graph path costs, namely $d_{Y_0}$, while in any metric space path length is at least endpoint distance. This establishes the length metric property. Compact length spaces are geodesic by reparametrizing nearly minimal curves with bounded constant speed, extracting a uniformly convergent subsequence and using lower semicontinuity of length.

\subsection{Topology of the quotient and doubling the balls}
The compact convex body $P$ has nonempty interior in $\mathbb R^n$, and is homeomorphic to the closed $n$-ball, with its topological boundary mapped to the unit sphere (for example use radial rescaling from the origin). Define a continuous map $G:P\to P$ which keeps $z$ fixed and rescales the fiber variable $v$ radially. For $\sigma(z)=\min(1,\rho(z))$, use the piecewise linear radius map with nodes
\[
 (0,0),\qquad (1,\sigma(z)),\qquad (2,2).
\]
Directions are preserved when the new radius is nonzero, and a zero radius maps to the fiber origin. The map is continuous including at $v=0$, since the new radius tends uniformly to zero there. It is surjective, because for each $z$ the radius map attains every value between zero and two. If $z\notin E$ it is strictly increasing in radius, so no fibers are identified. If $z\in E$, it collapses exactly the closed fiber unit ball and is injective outside that ball. Thus it has exactly the equivalence classes described for $f_0$. Consequently $G$ induces a homeomorphism $\Phi:Y_0\to P$: the map is well defined, continuous by the compact-to-Hausdorff quotient property of $f_0$, and bijective from a compact space to a Hausdorff one. Also $G$ is the identity on the boundary of $P$: at fiber radius two its radius map fixes the boundary, and for $z\in\partial Q$ we have $\rho(z)\ge1$, hence $\sigma(z)=1$ and the fiber map is the identity.

Replace $\sigma(z)$ by $\max(\sigma(z),1/j)$ for integers $j\ge1$. The resulting maps $G_j$ are homeomorphisms of $P$ (strictly increasing fiber radii with continuous inverse depending on $z$), fixed on the entire boundary, and converge uniformly to $G$ in the Euclidean coordinate topology, since the radius perturbation is uniformly at most $1/j$. By uniform continuity of $\Phi^{-1}$ on compact $P$ and the parameter homeomorphism for $X_0$, the maps from $X_0$ to $Y_0$ given by $\Phi^{-1}\circ G_j$ converge uniformly to $f_0$ and agree with it on the boundary.

Now double each ball separately along the identity of its two boundary copies, with the induced length distance: call the doubles $X$ and $Y$. They are topologically $S^n$. To justify the metric assertions, each identical half is isometrically embedded in its double, since any path leaving a half can be folded back into that half by identifying the two copies without increasing length. Equivalently the cross-half distances are the minimum over common boundary points of the sum of the two within-half distances; any connecting path reaches some boundary point and its length bounds this sum from below by folding, and conversely the two within-half geodesics yield a path attaining the minimum. Compactness of the boundary gives attainment. These formulas define the doubled length metric and its topology agrees with the topological gluing, by compactness and continuity of boundary identifications. Both doubles are compact length spaces, hence geodesic.

Because the boundary approximating maps agree on that boundary, they extend to homeomorphisms of the doubles, converging uniformly to the continuous surjection $f:X\to Y$ obtained by the two copies of $f_0$. The exceptional sets $A$ and $B$ are now the unions of their two interior copies. No boundary point is exceptional: on the boundary either $\rho\ge1$ or $|v|=2$, so $r>0$. The two copies of $B_0$ are disjoint compact sets and hence their union is totally disconnected. 

On the complement of $A$, the map is a homeomorphism and the two-point distance ratio remains $w=r^{-\alpha}$, with the two functions agreeing continuously on the gluing boundary. Indeed same-half distances are unchanged, while opposite-half distances are sums minimized over boundary points. For points in opposite halves tending to a boundary point $x$, their source and target distances tend to zero, so any minimizing intermediate boundary point in either the source or the target must also tend to the corresponding boundary point, by the nonnegative distance sums and compactness. The comparison $1\pm\delta$ about the value $w(x)$ therefore applies to both segments in each minimizing sum, giving the same two-sided scale comparison for cross-half distances. The function $r$ extends symmetrically to a $2$-Lipschitz function on the double $X$ by applying its same-half bound to the two segments and using agreement on the boundary.

Finally for $e\in E$ the entire fiber ball is isometric to the Euclidean unit $k$-ball in $X_0$, because a straight segment at fixed $e$ has exactly Euclidean length, while the Euclidean fiber projection supplies the reverse distance bound. Isometric embedding of a half into the double preserves this conclusion for every non-singleton fiber of $f$.

\section{Volume of the graph and of the exceptional image}\label{sec:volume}
All constants in this section may depend on $n,k$ and hence on $b,\beta$ but are independent of $T\ge1$. We first work on a single half and then sum over the doubles.

\subsection{Tubular estimates and area of graph pieces}
For $0<u\le1$, the Euclidean tubular volume of $E$ in $Q$ satisfies
\begin{equation}\label{tube}
 |\{z\in Q:\rho(z)\le u\}|\le C u^{m-\beta}.
\end{equation}
Choose $j$ with $b^{-j}\le u<b^{1-j}$, and use the $2^j$ level-$j$ intervals covering $C$. Since $2^j=(b^{-j})^{-\beta}\le b^\beta u^{-\beta}=2u^{-\beta}$, their $u$-neighborhoods in $\mathbb R^m$ are covered by this many balls of radius at most $2u$. Their total Euclidean volume is bounded by the right side.

The subset lying over the whole base set $E$ is graph Hausdorff $n$-null, even without collapsing its fibers. For a fixed $v$, the points over each retained level-$j$ interval of $C$ have graph diameter at most $CT b^{-j\beta}=CT2^{-j}$ by \eqref{localpath}, including the level-zero interval after changing the constant if necessary. Partition the fiber ball of radius two into at most $C 2^{kj}$ subsets of diameter at most $C'2^{-j}$, using a Euclidean mesh. For all points over any one Cantor interval and in one such fiber subset, first change $e$ at the fixed fiber point by the preceding graph path bound, then change $v$ at fixed $e$ at Euclidean cost. Thus each product piece has graph diameter at most $CT2^{-j}$. There are at most $C2^{(1+k)j}$ pieces of this type covering the entire set over $E$. Their normalized Hausdorff $n$-cost is at most
\[
 CT^n2^{(1+k-n)j},
\]
which tends to zero because $k\le n-2$. Their diameters tend to zero for fixed $T$, proving that the set is $\HH_X^n$-null. The same argument covers also the part of the topological boundary lying over $E$.

On the part where $\rho>0$, the graph parametrization is locally bi-Lipschitz (for the intrinsic metric by the straight base path upper bound on small convex base neighborhoods, and the orthogonal projection lower bound). At almost every such base point it has differential norm
\begin{equation}\label{norms}
 p_z(\xi,\eta)=\sqrt{ |\xi|^2+|\eta|^2+(DH(z)\cdot\xi)^2},\qquad
 q_{z,v}=w(z,v)p_z\quad\text{on the target}.
\end{equation}
To verify \eqref{norms}, remove from the first coordinate axis all points of $C$ and all midpoints of its complementary intervals. Their union has Lebesgue one-dimensional measure zero, since $C$ has length zero. For the remaining values of $z_1$, the nearest point of $C$ is locally a fixed endpoint of one interval (or an outer endpoint of $[0,1]$). Since
$\rho(z_1,z_\perp)^2=\dist(z_1,C)^2+|z_\perp|^2$, the function $H$ is smooth there. On each interior coordinate patch the norm formula for the intrinsic graph follows by comparing the ambient Euclidean chord lower bound and the length of the lifted straight base segment upper bound, using continuity of $DH$ on the patch. In detail for nearby base points $z,z'$ and fiber points $v,v'$, the graph chord equals the norm $p_z(z'-z,v'-v)$ up to $o(|(z'-z,v'-v)|)$ by differentiability, and the straight segment's graph length satisfies the same first-order expansion since its derivatives converge uniformly to those at the fixed point. The target differential's formula follows by the two-point local ratio already proved. 

The excluded parameter set with $\rho>0$ (including parameter-domain boundary) is Lebesgue $n$-null; it is covered by countably many locally Lipschitz charts and hence gives a null set in $X_0$. Wherever outside $A_0$ its target image is null by the established complement local Lipschitz bounds. The excluded subset with $\rho=0$ has just been proved source null, and the part of that subset with $|v|>1$ is target null by local Lipschitzness of the quotient there. This leaves only $B_0$ requiring a separate target calculation.

The differential norms in \eqref{norms} give source and target area densities with respect to base Lebesgue measure $\dd z\,\dd v$ equal to the square roots of their Gram determinants. This follows from local norm comparison and Hausdorff measure scaling: a norm given by a positive definite quadratic form of matrix $M$ is isometric to Euclidean space through the linear map $M^{1/2}$, whose volume factor is $\sqrt{\det M}$. On sufficiently small smooth coordinate pieces the metric distances of all pairs differ from those in the fixed reference norm by factors $1\pm\delta$, as follows from the graph chord and straight segment bounds with uniformly varying derivative; the target uses the additional continuous factor $w$. The differential determinant on those pieces obeys the same volume-factor bounds, by comparison of unit ball volumes. Partition countably into disjoint pieces with such uniform bounds for each $\delta>0$ and use injectivity of the parametrizations on these domains. Sum the Hausdorff measure comparisons and let $\delta\downarrow0$. This gives the exact area density. Equivalently, this is the area formula for locally bi-Lipschitz metric parametrizations.

For $p_z$, the Gram matrix in $n$ base dimensions is the identity plus the rank-one matrix of the vector $(DH(z),0)$ with itself. On this vector's direction it has eigenvalue $1+|DH(z)|^2$, and on its orthogonal complement eigenvalue one. Thus
\begin{equation}\label{jac}
 J(p_z)=\sqrt{1+|DH(z)|^2}\le 1+T\beta\rho(z)^{\beta-1},
 \qquad J(q_{z,v})=w(z,v)^n J(p_z).
\end{equation}
The inequality uses that the derivative of the scalar distance function has norm at most one wherever it exists. Because the additional graph stretching is rank one, the Jacobian grows at most linearly in $|DH|$. The upper bound in \eqref{jac} involves $\rho^{\beta-1}$ rather than $\rho^{n(\beta-1)}$, yielding the integrable tube-layer exponent in the next subsection.

\subsection{Finite total volume and integrable polar energy}
The exceptional parameter sets described above, including the graph over $E$ and the gluing boundary, are $\HH_X^n$-null, and their images outside $B$ are $\HH_Y^n$-null. Thus the source volume and target volume off $B$ are computed by integrating the densities in \eqref{jac} over $\rho>0$ in both halves.
On a Euclidean tube layer $u/2<\rho\le u$ for $0<u\le1$, formulas \eqref{tube} and \eqref{jac} yield
\begin{align*}
 \HH_X^n\{u/2<\rho\le u\}
 &\le C (1+T\beta(u/2)^{\beta-1})u^{m-\beta}\le CT u^{m-1}.
\end{align*}
This includes the bounded fiber volume and both halves upon increasing $C$. The last inequality uses $T\ge1$ and $u\le1$. On $\rho>1$, the same density bound integrated over the fixed bounded parameter region gives total volume at most $CT$. Summing the dyadic tube-layer estimates therefore proves $\HH_X^n(X)\le CT$ because $m-1>0$.

As $r\ge T\rho^\beta$, the source polar energy on $u/2<\rho\le u$ is at most $CT^{1-n}u^{m-1-n\beta}$. On $\rho>1$ it is at most $CT^{1-n}$. The infinite values of $r^{-n}$ on its null zero set do not contribute to the Lebesgue integral. Hence
\begin{equation}\label{integral}
 \int_X r^{-n}\dd\HH_X^n\le
 CT^{1-n}\left(1+\sum_{j\ge0}2^{-j(m-1-n\beta)}\right)<\infty.
\end{equation}
Indeed $n\beta=1/2$ and $m\ge2$ make the exponent strictly positive. Similarly the target area density on the complement in \eqref{jac} has factor $w^n=r^{-\alpha n}$. Integrating over the same levels bounds the target area off $B$ by
\begin{equation}\label{ordinaryvolume}
 \HH_Y^n(Y\setminus B)
 \le CT^{1-\alpha n}
       \left(1+\sum_{j\ge0}2^{-j(m-1-\alpha n\beta)}\right)
 \le C'T^{2-n}.
\end{equation}
The positive exponent in the sum follows from $\alpha<1$ and $m-1-n\beta>0$, and the final power is $1-\alpha n=2-n$. In particular the target has finite measure off $B$.

\subsection{Exceptional image volume}
Let $\nu$ be the usual equal two-branch Bernoulli probability measure on $C$. For Euclidean ball radii $h$ with center in $C$ and $0<h\le1$, its mass has uniform bounds
\begin{equation}\label{cantor}
 c h^\beta\le\nu(B_C(e,h))\le C h^\beta .
\end{equation}
For the upper bound choose the construction scale $b^{-j}$ just smaller than $h$. The $j$-level disjoint intervals have gaps comparable to $b^{-j}$ (between adjacent intervals the smallest gap is $(b-2)b^{-j}$), so the Euclidean ball of radius $h$ meets at most a fixed number depending only on $b$ of these intervals. Each has mass $2^{-j}=b^{-j\beta}\le h^\beta$. For the lower bound choose a construction interval containing $e$ with length strictly less than $h$, at a scale within a factor $b$ of $h$ (or one further level at equality to fit open balls). All points of $C$ in that interval lie within the ball and have mass $2^{-j}\ge c h^\beta$. This proves \eqref{cantor}, also at Cantor endpoints.

Transport $\nu$ by $e\mapsto b_e$ to one half's exceptional image. By the lower comparison in \eqref{snow}, for every $0<R\le cT^{1/n}$ a target ball centered at $b_e\in B_0$ pulls back into the Euclidean ball in $C$ of radius $h=(R/(cT^{1/n}))^{n/\beta}\le1$ centered at $e$. Applying \eqref{cantor} gives ball mass at most $C h^\beta=C' R^n/T$. Enlarging the constant covers all larger radii as needed. Consequently for any sufficiently fine cover of that exceptional image by sets of diameter $d_i$, place a ball of radius at most $2d_i$ around a meeting point; the total mass one forces $\sum_i d_i^n\ge cT$. Sets of zero diameter have zero mass since the measure is nonatomic. This gives the Hausdorff lower bound.

For the upper bound use the $2^j$ retained Cantor intervals at level $j$. The image of each such interval intersected with $C$ has diameter at most $CT^{1/n} (b^{-j})^{\beta/n}=CT^{1/n}2^{-j/n}$ by the upper comparison in \eqref{snow}. The total normalized $n$-power cost for this cover is at most $CT$ for every $j$, with diameters tending to zero. Thus the upper Hausdorff measure bound follows. The same bounds hold for the second half; the halves embed isometrically and their exceptional compact subsets are disjoint. We conclude
\begin{equation}\label{exceptionvolume}
 cT\le \HH_Y^n(B)\le CT .
\end{equation}
Together with \eqref{ordinaryvolume}, this proves finiteness of the entire target area. The complement contains nonempty open smooth graph patches mapped by locally bi-Lipschitz maps, so it also has positive Hausdorff $n$-measure. Combining the estimates gives
\[
 \frac{\HH_Y^n(B)}{\HH_Y^n(Y)}
  =1-\frac{\HH_Y^n(Y\setminus B)}{\HH_Y^n(Y)}
  \ge1-C T^{1-n}.
\]
Choosing $T$ sufficiently large makes the ratio strictly greater than $1-\epsilon$.

\section{Completion of the modulus and measure conclusions}\label{sec:complete}
\noindent\emph{Proof of Theorem~\ref{main}.} The source function $r$ on the double is Lipschitz with zero set $A$, and its integrability hypothesis for Lemma~\ref{transfer} is exactly \eqref{integral}. The complement map is a homeomorphism and its local distance ratio is the continuous positive weight $w=r^{-\alpha}$. The compact set $B$ is totally disconnected, and both spaces have finite Hausdorff $n$-measure. All the hypotheses of Lemma~\ref{transfer} therefore hold; the two exceptional sets are zero-modulus sets, and for every curve family in $X$,
\[
 \Mod_n(f\Gamma)\ge\Mod_n(\Gamma).
\]
For families with no constant image curves this is an equality. As the map is a continuous surjection and a uniform limit of homeomorphisms, it is weakly $1$-quasiconformal in the sense of the question. Moreover, the constant $K=1$ is optimal: on any compact coordinate patch strictly off the exceptional set where both metric norms are locally bi-Lipschitz to Euclidean coordinates, a family of parallel short coordinate segments filling a small rectangle has strictly positive finite $n$-modulus (the usual one-dimensional H\"older bound and constant density on the rectangle, transferred by the bi-Lipschitz bounds). It has precisely the same modulus as its image by Lemma~\ref{transfer}. Thus no coefficient larger than one on the right side can hold for every curve family. Combining this with the fiber, topology and volume conclusions proves Theorem~\ref{main}.

\noindent\emph{Proof of Corollary~\ref{cor:nonadditive}.} Choose distinct vectors $v_1,v_2$ in the closed Euclidean unit $k$-ball, possible because $k\ge1$. In either half the two compact sets $E\times\{v_1\}$ and $E\times\{v_2\}$ are disjoint and each has image $B_0$ of positive $n$-measure. The image of their union is again $B_0$. Hence the image-volume set function takes the same strictly positive finite value on both sets and their union, contradicting finite additivity. This proves Corollary~\ref{cor:nonadditive}. The example separates image volume from conformal modulus: the target set $B$ can carry almost all of $\HH_Y^n(Y)$, although families of nonconstant curves meeting $B$ admit densities of arbitrarily small energy that vanish on $B$.

\section*{Declaration of AI assistance}
OpenAI's ChatGPT was used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.

\end{document}